\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Exact rank covers under arbitrary mixing}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Exponential Growth of Exact Rank Covers under Arbitrary Mixing},
  pdfkeywords={matroid representation, rank-preserving weak maps, fractional covering, direct sums}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cW}{\mathcal W}

\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\F}{\mathbb F}
\newcommand{\ch}{\operatorname{char}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Exponential Growth of Exact Rank Covers\\[2pt] under Arbitrary Mixing}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let $M$ be a finite matroid and fix a field $K$. A rank cover
expresses the rank of $M$ as the pointwise minimum of $K$-linear
ranks with the same total rank. Write $v$ for its fractional covering
number at order one. In a direct sum of $t$ copies, each choice
of $d$ sets must admit a common minimizing member of the cover. We prove
that the fractional weight is at least $(2-1/v)^{dt}$ whenever $v$
is finite, even if each matrix can mix all copies. For every fixed
feasible positive order, the integral and fractional exponential
rates coincide and vanish exactly for representable matroids.
The proof adds an atom at the empty set to a dual distribution
and contracts in two directions. For the Fano matroid in
characteristic different from two, the first three fractional
widths are $(7/6)^t$, $(7/5)^t$ and $(7/4)^t$, with unique optimal
weights on rank tables. We also prove a lower bound allowing
two-sided additive errors. For the same Fano matroid and fields,
suppose ranks may only be overestimated, by at most $\varepsilon t$.
At order one the list size grows exponentially for every fixed
$0\le\varepsilon<1/7$, while seven matrices suffice for
$\varepsilon\ge1/7$.
\end{abstract}


\section{Introduction}

Let $f$ be the rank function of a finite matroid $M$ on $E$. Fix a field
$K$. Consider the identity
\begin{equation}\label{eq:min}
      f(X)=\min_{1\le j\le n}\operatorname{rank}_K A_j[X]
      \qquad (X\subseteq E),
\end{equation}
where $A_j[X]$ consists of the columns indexed by $X$ and every $A_j$
has rank $f(E)$. Each matrix must preserve all independent sets of $M$.
Different matrices may supply the minimum at different sets. Over an
infinite field a finite list always exists, even if no single matrix
represents $M$.

What happens to the shortest list when one takes $t$ copies of $M$?
Choosing one matrix independently for each copy gives an exponential
upper bound. A single matrix can also use dependencies across blocks.
Its columns in a single copy may span more than $f(E)$ dimensions, and
the spans from different copies may intersect. We call this freedom
\emph{arbitrary mixing}. We prove that for every nonrepresentable
matroid with a finite list, even arbitrary mixing requires exponentially
many matrices.

\subsection{Exact covers}

Write $r=f(E)$ and $m=|E|\ge1$. A \emph{witness} is a $K$-linear column
rank $h$ on the same labelled set satisfying
\begin{equation}\label{eq:legal}
        h(X)\ge f(X)\quad (X\subseteq E),\qquad h(E)=r.
\end{equation}
Thus $M$ is a rank-preserving weak-map image of the represented
matroid \cite{cho,oxley}. We identify witnesses with the same rank
table. The set $\cW_K(M)$ of these tables is finite even when
$K$ is infinite.

An order-$d$ test is a tuple $\mathbf X=(X_1,\ldots,X_d)$ of subsets of
$E$, where $d\ge0$. A witness passes it if $h(X_j)=f(X_j)$ for
\emph{every} $j$. Repetitions are allowed. Every witness passes
the unique empty tuple $()$ at order zero. This is distinct from
the order-one test $(\varnothing)$. For $d>0$, shorter lists
can be padded to length $d$ with empty sets.
The \emph{width} $w_d(M)$
is the minimum size of a list containing a passing witness for each test.
In particular, $w_1(M)$ is the least $n$ in \eqref{eq:min}.
The fractional width is
\begin{equation}\label{eq:LP}
 w_d^*(M)=\min\left\{\sum_{h\in\cW_K(M)}z_h:
 z_h\ge0,\quad\sum_{h\ {\rm passes}\ \mathbf X}z_h\ge1
 \text{ for every }\mathbf X\right\}.
\end{equation}
An infeasible test makes both widths infinite. Denote the least such
nonnegative order by $\delta(M)$, the \emph{obstruction depth}
\cite[Definition~3.1 and Lemma~5.1]{li}. Thus $\delta(M)=0$ exactly
when $\cW_K(M)=\varnothing$. We set $\delta(M)=\infty$ if every
order is feasible. We suppress the fixed field from
the notation. Testing all subsets at once shows that $\delta(M)=\infty$
exactly when $M$ is $K$-representable.

On disjoint copies $E_i$ write $M_t=M^{\oplus t}$ and
$F_t(X)=\sum_{i=1}^t f(X\cap E_i)$, using the given identifications
$E_i\simeq E$. The only total-rank condition on a witness for $M_t$
is $h(\bigcup_i E_i)=tr$. All logarithms are natural.

\begin{theorem}[Growth of exact covers]\label{thm:main}
For every field $K$, every finite matroid $M$ and every $t\ge1$,
$\delta(M_t)=\delta(M)$. For each positive integer $d$ the
following alternatives hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $M$ is $K$-representable, both widths are one at every order.
\item If $M$ is not $K$-representable and $1\le d<\delta(M)$, put
$v=w_1^*(M)$. Then $1<v<\infty$ and
\begin{equation}\label{eq:main}
    \left(1+\frac1{\delta(M)}\right)^{dt}
    \le (2-1/v)^{dt}\le w_d^*(M_t)\le w_d^*(M)^t .
\end{equation}
The limits
\begin{equation}\label{eq:rate}
 R_d(M)=\lim_{t\to\infty}\frac{\log w_d(M_t)}t
       =\lim_{t\to\infty}\frac{\log w_d^*(M_t)}t
       =\inf_{t\ge1}\frac{\log w_d^*(M_t)}t
\end{equation}
exist and belong to $[d\log(2-1/v),\log w_d^*(M)]$.
\item If $d\ge\delta(M)$, both widths are infinite for every $t$.
\end{enumerate}
Over an infinite field, order one is always feasible.
\end{theorem}

In particular, over an infinite field, $w_1(M_t)=\exp(o(t))$ if and
only if $M$ is representable. There is a quantitative version for
different summands. Whenever $v_i=w_1^*(N_i)$ is finite for each $i$,
for every $d\ge1$ we have
\begin{equation}\label{eq:hetero}
   w_d^*\left(\bigoplus_{i=1}^t N_i\right)
           \ge\prod_{i=1}^t (2-1/v_i)^d.
\end{equation}

For a finite-field boundary case, take $M=U_{2,4}$ over $\F_2$.
A witness would require four distinct nonzero directions in
$\F_2^2$, which has only three. Thus already the empty tuple has
no witness. At the other extreme the zero rank is represented by
the zero matrix over every field.

\subsection{Background and method}

The interpolation problem in \cite{li} asks how many prescribed ranks
can be matched simultaneously. Over an infinite field any four can be
matched, while five can fail. The same work computes the first two
fractional widths of powers of the V\'amos matroid. Those computations
use special families of circuit-hyperplanes. The question addressed
here is whether every failure of representability forces a positive
rate, even in the absence of such a family. Our proof uses the
adapted-basis contraction of \cite{li} and a dual distribution on
arbitrary subsets. Pairing each subset with the empty set makes the
two choices compatible with one basis. This gives \eqref{eq:hetero}
without any structural assumption on the support of the distribution.

If every matrix is a direct sum, its successful tests form a
Cartesian product of local success sets. The product theorem for
fractional hypergraph covers \cite[Theorems~1.6.1--1.6.2]{su}
then gives the exact fractional cost $w_d^*(M)^t$ and the
corresponding asymptotic integral cost. Mixing changes the sets
available for the cover. The matrix in Example~\ref{ex:mixed}
is exact at both $(\varnothing,\varnothing)$ and $(E,E)$, yet
fails at $(E,\varnothing)$. The product theorem alone therefore
does not give a lower bound for the larger class.

The pointwise minimum also appears in matroid intersection.
B\'ar\'asz et al.\ \cite{barasz} study optimization given the
minimum ranks of two matroids. Here the target rank is specified
and the size of its linear decomposition is unknown. Intersections
of independent-set families provide a related measure of
representation size \cite{ff}. Flat covers \cite{pv} certify nonbases.

Recovering all ranks requires more information than detecting
dependence. Even with linear
witnesses, detecting all dependent sets of $M_t$ takes at most
$w_1(M)$ matrices whenever this number is finite. Indeed, repeat each
member of a one-copy list identically in every block. A dependent set
has a dependent component, whose rank is correct in some member of
the list. That repeated matrix detects dependence of the whole set.
In contrast, \eqref{eq:min} requires the full rank deficit to be
recovered by a single member of the list at each set.

Section~\ref{sec:exact} proves the growth theorem. Section~\ref{sec:sharp}
gives a criterion for sharper bounds and evaluates the first three
orders on the Fano matroid. Section~\ref{sec:robust} treats additive
error by controlling both signs of conditional rank discrepancies.
Section~\ref{sec:gap} distinguishes an optimal local parameter
from the sharp one-sided error threshold for the Fano matroid.

\section{From a single test to arbitrary direct sums}\label{sec:exact}

\subsection{Feasibility and contraction}

\begin{lemma}[Single tests {\cite[Theorem~6.2]{li}}]\label{lem:one}
If $K$ is infinite, each $A\subseteq E$ is passed by some witness.
\end{lemma}
\begin{proof}
The zero rank case is immediate. In $K^r$ prescribe the columns of
$A$ to lie in a fixed coordinate subspace of dimension $f(A)$ and
leave the remaining columns free. For each basis $B$ of $M$, the
determinant on $B$ is a nonzero polynomial in the allowed entries.
Indeed $|B\cap A|\le f(A)$, so the columns of $B$ can be assigned
distinct coordinate vectors. The product of these determinants is a
nonzero polynomial and has a nonzero value over $K$. At that value
every independent set stays independent, giving domination and the
right total rank. The imposed subspace gives equality on $A$.
\end{proof}

A basis $B$ of $M$ is \emph{adapted} to $A$ if $|B\cap A|=f(A)$.
One can always extend a basis of $A$ to such a $B$. Every basis is
adapted to $\varnothing$.

\begin{lemma}[Adapted contraction {\cite[Lemma~9.1]{li}}]\label{lem:contract}
Let $h$ witness $M\oplus N$ and let $f,g$ be the respective target
ranks. For any basis $B$ of $M$, the function
$h_B(X)=h(B\cup X)-|B|$ on the ground set of $N$ witnesses $N$.
For every $A$ to which $B$ is adapted,
\begin{equation}\label{eq:contract}
 0\le h_B(X)-g(X)\le h(A\cup X)-f(A)-g(X).
\end{equation}
\end{lemma}
\begin{proof}
Domination gives $h(B)=|B|$. Quotient by the span of the columns
of $B$ and retain the columns of $N$. Domination gives the lower
bound, and the total rank of $h$ bounds the rank of the quotient
by $r(N)$. Finally, adjoining $B\setminus A$ to $A\cup X$ adds at
most $|B|-f(A)$ dimensions. This gives the upper bound.
\end{proof}

\begin{proposition}\label{prop:sum}
For any two summands,
\[
   \delta(M\oplus N)=\min\{\delta(M),\delta(N)\}.
\]
For $u=w_d$ or $w_d^*$ the bounds are
$\max\{u(M),u(N)\}\le u(M\oplus N)\le u(M)u(N)$.
\end{proposition}
\begin{proof}
Fix a basis of $N$. Contract it in each global witness and use
Lemma~\ref{lem:contract} with the empty test in $N$. Every test
on $M$ passed before contraction is still passed. For fractional
covers transfer each weight to the contracted table, adding weights
when tables coincide. This proves one lower bound, and interchanging
the summands gives the other. For the upper bound take direct sums
of witnesses, multiplying weights in the fractional case. Each test
restricts to a test of the same order in each summand. The product
of the two passing masses is at least one. Feasibility therefore holds
exactly when it holds in both summands, including at order zero.
\end{proof}

\subsection{A product distribution for the lower bound}

For a finite width, linear programming duality in \eqref{eq:LP} gives
\begin{equation}\label{eq:dual}
 \frac1{w_d^*(M)}=\min_{\mu}\max_{h\in\cW_K(M)}
       \PP_{\mathbf X\sim\mu}\{h\text{ passes }\mathbf X\}.
\end{equation}
Indeed, dual weights on tests have total mass at most one on the tests
passed by any one witness. Normalize an optimal dual solution to a
probability measure. Conversely, divide any probability measure by
the maximum passing probability. Both extrema are attained.

\begin{lemma}[Adding mass at the empty set]\label{lem:empty}
Let $\mu$ be a law on subsets of $E$ such that each witness of $M$
passes a random subset with probability at most $1-\rho$, where
$0\le\rho\le1$. Define
\begin{equation}\label{eq:tilt}
           \nu=\frac{\mu+\rho\,\delta_{\varnothing}}{1+\rho},
\end{equation}
where $\delta_{\varnothing}$ is unit mass at the empty set.
Let $\lambda$ be a law on subsets of the ground set of $N$, under
which each witness of $N$ succeeds with probability at most $b$.
Then any witness of $M\oplus N$ passes the union of independent
draws from $\nu$ and $\lambda$ with probability at most $b/(1+\rho)$.
\end{lemma}
\begin{proof}
Fix a global witness $h$. Draw $A\sim\mu$ and $X\sim\lambda$
independently. Write
\[
  D=\{h(X)=g(X)\},\qquad
  H=\{h(A\cup X)=f(A)+g(X)\},
\]
where $g$ is the rank function of $N$.
Fix $A$. Choose a basis of $M$ adapted to $A$ without observing $X$.
It is also adapted to the empty
set. By \eqref{eq:contract}, the \emph{same} contracted witness of
$N$ passes $X$ on $D\cup H$. Hence $\PP(D\cup H\mid A)\le b$,
and averaging gives $\PP(D\cup H)\le b$.

Now fix $X$ and contract a basis of $N$ adapted to $X$, chosen
independently of $A$.
The resulting witness of $M$ passes $A$ on $H$, so
$\PP(H\mid X)\le1-\rho$. Since $D$ depends only on $X$,
$\PP(D\cap H)\le(1-\rho)\PP(D)$. Combining the two estimates gives
\[
 \rho\PP(D)+\PP(H)
 =\PP(D\cup H)+\PP(D\cap H)-(1-\rho)\PP(D)
 \le b .
\]
Divide by $1+\rho$. The left side then equals the passing probability
under the required product law.
\end{proof}

The two contractions have different purposes. One controls a union
of events and the other controls their overlap. Merely bounding the
success probability in each coordinate with all others fixed would
not give a product bound.

\subsection{Concatenating tests and rounding covers}

For any fixed target $N$ and positive integers $a,b$,
\begin{equation}\label{eq:concat}
     w_{a+b}^*(N)\ \ge\ w_a^*(N)w_b^*(N).
\end{equation}
Indeed, an infeasible shorter test remains infeasible after padding.
Otherwise draw optimal dual tests in \eqref{eq:dual} at orders $a$
and $b$ independently and concatenate them. For a fixed witness the
two passing events are independent, so their probabilities multiply.
Averaging the covering constraints proves \eqref{eq:concat}. This
generalizes the concatenation used for V\'amos in \cite[Section~10]{li}.
Independence here is between tests on a fixed target. It places no
condition on the columns of a witness.

\begin{proof}[Proof of \eqref{eq:hetero} and Theorem~\ref{thm:main}]
In each summand choose a minimizing law in \eqref{eq:dual} at order
one and take $\rho_i=1-1/v_i$. Starting with the empty direct sum
and success probability one, iterate Lemma~\ref{lem:empty}. The
resulting product law bounds every passing probability by
$\prod_i(1+\rho_i)^{-1}$. By duality this gives \eqref{eq:hetero}
at order one. Apply \eqref{eq:concat} to the entire direct sum
to obtain the $d$th power.

For $M_t$, the depth and the upper bounds follow from
Proposition~\ref{prop:sum}. In the nonrepresentable feasible case,
put $\delta=\delta(M)$. The uniform law on a smallest infeasible
family of $\delta$ sets forces each witness to miss with probability at
least $1/\delta$. Hence $1-1/v\ge1/\delta$. Taking all $N_i=M$ in
\eqref{eq:hetero} now proves \eqref{eq:main}.

Write $v_t=w_d^*(M_t)$ and $u_t=w_d(M_t)$. The sequence
$\log v_t$ is subadditive, so its normalized limit equals its
infimum by Fekete's lemma. To compare with integral covers, let $z$
be the number of cyclic flats of $M$, that is, flats whose
restrictions have no coloops. For each $A\subseteq E$ one has
\[
 f(A)=\min_{C\ {\rm cyclic\ flat}}\{f(C)+|A\setminus C|\}
\]
by the cyclic-flat formula \cite[arXiv version, eq.~(2.1)]{bonin}. If $C$ attains
the minimum, exactness at $C$ forces exactness at $A$ by domination
and the bound of one on each column increment. The same argument
applies to a union of $t$ sets by choosing a minimizer in each
block and summing the target identities. Thus $z^{td}$ tests
suffice, as in \cite[Proposition~5.2]{li}.

Sample $n=\lceil v_t(1+td\log z)\rceil$ witnesses independently
with probabilities proportional to optimal weights. A test is
missed with probability at most $\exp(-n/v_t)$. The expected number
missed among these tests is at most $e^{-1}$. Hence, by the usual
covering estimate \cite{lovasz,li},
\begin{equation}\label{eq:round}
    v_t\le u_t\le\lceil v_t(1+td\log z)\rceil.
\end{equation}
This proves \eqref{eq:rate} for fixed $d$. A representation gives
one witness at every length by taking direct sums. The remaining
statements follow from the depth formula and Lemma~\ref{lem:one}.
\end{proof}

\begin{corollary}\label{cor:nonbases}
If $M$ is nonrepresentable and $w_1(M)<\infty$, let $b$ be the
number of $r$-element nonbases of $M$. Then $b>0$ and
$w_d^*(M_t)\ge(1+1/b)^{dt}$ for $d\ge1$.
\end{corollary}
\begin{proof}
Every target basis stays a basis. A witness passing all $r$-element
nonbases would have exactly the bases of $M$, and so would represent
it. Thus these nonbases form an infeasible family.
\end{proof}

\section{Sharp bounds from simultaneous tests}\label{sec:sharp}

The distribution in Lemma~\ref{lem:empty} works for every matroid.
When many tests share an adapted basis one can sometimes dispense
with the empty test, and obtain the exact fractional optimum.

\subsection{A criterion for products}

We abstract the two contractions in the V\'amos argument of
\cite[Proposition~9.3]{li}. A row denotes one of the $d$ sets to
be matched. A column of the resulting array records the choices
in one copy. In particular a column of this array is a tuple of
sets, separate from the columns of the representing matrix.

Let $\cA$ be a family of subsets of $E$ that no one witness passes
in its entirety. Consider two random choices from $\cA$. The first is
an ordered tuple $(A_1,\ldots,A_d)$ and the second is a subfamily $T$.
Require that each possible tuple admits a common adapted basis and
that each possible $T$ admits a common adapted basis. The two laws
may be different. Suppose that for all $S_1,\ldots,S_d\subseteq\cA$
with $\bigcup_j S_j\ne\cA$,
\begin{equation}\label{eq:elig}
 \PP\{A_j\in S_j\text{ for all }j\}
 \le \beta\,\PP\{T\cap S_j\ne\varnothing\text{ for all }j\},
 \qquad 0<\beta\le1.
\end{equation}

\begin{proposition}\label{prop:elig}
Under these assumptions $w_d^*(M_t)\ge\beta^{-t}$ for every $t$.
\end{proposition}
\begin{proof}
Draw the ordered tuple independently in each block. Form the $d$
global sets by taking unions along each row. We show by induction
that the probability of passing all rows is at most $\beta^t$ for
every fixed global witness. The empty product has probability one.

Fix the rows $X_1,\ldots,X_d$ in the last $t-1$ blocks. Let $S_j$
be the first-block choices $A\in\cA$ for which the witness is exact
at $A\cup X_j$. In each of the last blocks the sampled tuple has a
common adapted basis. Their union is adapted to every $X_j$.
Contracting this union leaves a single first-block witness passing every
member of $\bigcup_j S_j$, by Lemma~\ref{lem:contract}. The union
is therefore proper.

Apply \eqref{eq:elig} conditionally and draw $T$ independently of
the last blocks. For each possible $T$ fix a common adapted basis
of the first block in advance. If $T$ meets each $S_j$, contraction
by this basis leaves one witness passing all $X_j$, even if different
members of $T$ gave the different hits. The contracted witness
depends on $T$ and the original witness alone. For fixed $T$ the
induction hypothesis bounds its passing probability by $\beta^{t-1}$.
Averaging proves the claim, and summing the covering constraints
against the test distribution proves the proposition.
\end{proof}

\subsection{The Fano matroid}

Label the seven nonzero binary vectors in dimension three by the
integers $1,\ldots,7$ using their binary digits, least significant
digit first. Let $F_7$ be their binary column matroid. We abbreviate
triples by strings of labels. The lines, namely the triples of rank
two, are
\begin{equation}\label{eq:lines}
       123,\quad145,\quad167,\quad246,\quad257,\quad347,\quad356.
\end{equation}
All remaining subsets have rank $\min(3,|X|)$. We recall the
characteristic obstruction and the single-line relaxations
\cite{oxley}, giving the details used below. For a related use
of Fano incidence in characteristic-dependent inequalities for
subspace ranks, see \cite[arXiv version, Section~8.1]{dfz}. Here each element
carries a single vector.

\begin{lemma}\label{lem:fano}
Suppose $\ch K\ne2$. No witness for $F_7$ passes all seven lines.
For each line there is a witness whose only error is an excess of one
on that line. Consequently $\delta(F_7)=7$ and, for $1\le d\le6$,
\begin{equation}\label{eq:localF}
      w_d(F_7)=d+1,\qquad w_d^*(F_7)=\frac7{7-d}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose a witness is exact on the first six lines in \eqref{eq:lines}.
Take $124$ as the coordinate basis. The column $7$ has three nonzero
coordinates since it forms a basis with any two of these axes.
Rescale so that $7=(1,1,1)$. The two lines through each of $3,5,6$ among these six force, up to
scaling,
\[
   3=(1,1,0),\qquad 5=(1,0,1),\qquad 6=(0,1,1).
\]
Their determinant is $-2$, so $356$ fails. Conversely use the
binary columns themselves in $K^3$, writing the resulting matrix as
$V$. Every binary basis has an odd integer determinant, necessarily
$\pm1$ since a $3\times3$ zero-one determinant has absolute
value at most two. Indeed a determinant of absolute value three
would require all three products of one sign to equal one, forcing
all nine entries to be one. The first six line relations persist and $356$
becomes a basis. The binary linear group is transitive on lines, so
relabel to obtain all seven possibilities.

Any $d$ witnesses can be defeated by choosing one missed line per
witness. Conversely $d+1$ distinct single-line relaxations suffice.
Giving each of the seven relaxations weight $1/(7-d)$ covers all
tests. A uniform $d$-subset of lines avoids a fixed missed line
with probability $(7-d)/7$, giving the reverse fractional bound.
\end{proof}

\begin{theorem}[Three exact fractional widths]\label{thm:F}
For $\ch K\ne2$ and every $t\ge1$,
\begin{equation}\label{eq:F}
 w_1^*(F_7^{\oplus t})=(7/6)^t,\qquad
 w_2^*(F_7^{\oplus t})=(7/5)^t,\qquad
 w_3^*(F_7^{\oplus t})=(7/4)^t .
\end{equation}
The $t$-th roots of the corresponding integral widths converge
respectively to $7/6$, $7/5$ and $7/4$.
\end{theorem}
\begin{proof}
The upper bounds follow from \eqref{eq:localF} and
Proposition~\ref{prop:sum}. For the reverse bounds take $\cA$ to be
the seven lines. Two distinct lines have a common adapted basis
consisting of their intersection point and one further point on
each. Call a triple of distinct lines a triangle if the three do
not share a point. Its three pairwise intersections are noncollinear,
since two are on the first line and the third is off it. They give a
common adapted basis. There are $\binom73-7=28$ triangles.

At order one draw one uniform line and take $T$ to be a uniform
unordered pair of distinct lines. If $s=|S_1|\le6$, the two
probabilities in \eqref{eq:elig} are $s/7$ and $s(13-s)/42$.
Their ratio for $s>0$ is at most $6/7$.

At order two draw a uniform ordered pair of distinct lines, and take
$T$ to be a uniform unordered pair. Write $c=|S_1\cap S_2|$ and let
$Q$ count unordered pairs meeting both sets. Of these, $\binom c2$
have two successful orientations, and at least $c$ have none, by
pairing a common member with one fixed line outside the union.
The number of successful orientations is therefore at most
$Q+c(c-3)/2$. Also $Q\ge c(13-c)/2$ by counting pairs meeting the
intersection. As $0\le c\le6$, we have
$7c(c-3)/2\le3Q$. Dividing by $42$ gives \eqref{eq:elig} with
$\beta=5/7$.

At order three let $T$ be a uniform triangle and use a uniform
ordering of a uniform triangle as the test. Lemma~\ref{lem:triangle}
below gives \eqref{eq:elig} with $\beta=4/7$, since the two
probabilities are $a/168$ and $b/28$ in its notation.
Proposition~\ref{prop:elig} now gives the three lower bounds.
The integral limits follow from \eqref{eq:round}.
\end{proof}

\begin{lemma}[Counting ordered triangles]\label{lem:triangle}
Let $S_1,S_2,S_3$ be sets of Fano lines whose union omits a line.
Let $a$ count ordered triangles $(A_1,A_2,A_3)$ with $A_j\in S_j$
for every $j$, and let $b$ count unordered triangles meeting every
$S_j$. Then $7a\le24b$.
\end{lemma}
\begin{proof}
Fix an omitted line $Z$. Call an unordered triangle a hit if it
meets every $S_j$, and write $a_T$ for the number of orderings of
$T$ counted in $a$. Each hit has weight $24$. We distribute the
total weight $24b$ so that every triangle $T$ receives at least
$7a_T$.

Among the six lines other than $Z$, mark a pair if its intersection
point lies on $Z$. These pairs form a perfect matching, one pair
at each point of $Z$. For a triangle $T$ avoiding $Z$, let $k(T)$
be the number of unmarked pairs in $T$. Thus $k(T)=2$ or $3$.
Each unmarked pair in $T$ forms a triangle with $Z$.

A hit avoiding $Z$ keeps its own weight. This suffices whenever
$a_T\le3$. If $a_T\ge4$, every $S_j$ contains at least two lines
of $T$, since a forced choice in one position permits at most two
orderings. Every pair in $T$ therefore meets all three sets. For
each unmarked pair request $18/k(T)$ units from the hit formed by
that pair and $Z$. This brings the weight to $42\ge7a_T$.

To check that all requests can be met, fix a hit $\{Z,A,B\}$.
Of the five other lines besides $A,B$, precisely one passes through
$A\cap B$. Removing it and $Z$ leaves three ways to complete $A,B$
to a triangle avoiding $Z$. Two choices are the respective marked
partners of $A$ and $B$. Neither can pass through $A\cap B$, since
a marked partner meets its respective line on $Z$. The remaining
choice forms no marked pair. The total request is therefore at most
$9+9+6=24$. Triangles containing $Z$ have no successful ordering
themselves, and a non-hit also has none. Summation proves the inequality.
\end{proof}

At order one \eqref{eq:main} gives $(8/7)^t$ here. The exact base exceeds this lower bound by $1/42$. Thus the
general estimate detects exponential growth without determining
the optimum. In characteristic two the binary matrix represents
$F_7$ and every width is one.

\subsection{Equality and uniqueness}

The three formulas in Theorem~\ref{thm:F} give more than the
cost of a cover. Equality determines which rank tables can occur.

\begin{theorem}\label{thm:rigid}
Let $\ch K\ne2$, $1\le d\le3$ and $t\ge1$. After identical rank
tables are identified, the optimal fractional cover of
$F_7^{\oplus t}$ is unique. It assigns weight $(7-d)^{-t}$ to
each of the $7^t$ direct sums of single-line relaxations and zero
to every other table.
\end{theorem}
\begin{proof}
Write $\beta=(7-d)/7$. We first identify the equality cases in
\eqref{eq:elig} for the distributions used in Theorem~\ref{thm:F}.

\smallskip\noindent\emph{Local equality.}
If the left side of \eqref{eq:elig} is positive and equality
holds, all $S_j$ consist of the same six lines. At order one this
follows from $6/(13-s)=6/7$. At order two equality requires
$7c(c-3)/2=3Q>0$, and the bound $Q\ge c(13-c)/2$ forces $c=6$.

At order three use the weights in Lemma~\ref{lem:triangle}.
In equality, every hit avoiding $Z$ must have all six orderings
successful. Otherwise its final weight strictly exceeds $7a_T$.
Also every hit containing $Z$ must pay out its entire weight,
and hence all three of its possible recipients are hits with six
successful orderings. Take one successful triangle $T$ avoiding
$Z$. For every unmarked pair in $T$ the triangle formed with $Z$
is a hit. The three recipients for this pair together use every
line except $Z$ and the third line through the intersection of
the pair. Each of these five lines therefore belongs to every $S_j$.
Use two different unmarked pairs in $T$. Their respective third
lines are different, since the line through the two intersection
points is the common member of the pairs. Thus all six lines
other than $Z$ belong to each $S_j$. Conversely, omitting the same
one line in every row gives equality at each of the three orders.
Every possible $T$ then meets all rows, and symmetry gives
probability $(7-d)/7$ of avoiding the omitted line in the draw.

\smallskip\noindent\emph{Global equality.}
Suppose a witness $h$ passes the random array with probability
$\beta^t$. Any block $i$ can be put first in Proposition~\ref{prop:elig}.
The conditional inequality \eqref{eq:elig} must be an equality
for every choice of the other blocks in the support, since a
strict inequality at any such choice would give a strict inequality
after averaging. Fix the other blocks in a successful array.
Local equality shows that in block $i$ each of six lines can occur
in each specified row while the array remains successful. Indeed,
for $d=3$ any one of the six lines extends to a triangle among
the six, and for $d\le2$ this property is immediate.

We claim that in every successful array each row stays exact after
any set of blocks is deleted from that row. Here $h$ is kept fixed.
If two sets are exact and form a modular pair for the target, their
intersection is exact as well. This follows by submodularity of $h$
and domination, since equality holds in the target submodular
inequality.

Induct on the number of deleted blocks, simultaneously for all
successful arrays. The assertion starts with no deletions. Suppose
it holds after deleting a set $J$ and choose $i\notin J$.
Keep all other entries of the original array fixed, including those
in $J$. In a chosen row let $C$ be the union outside $J\cup\{i\}$.
Varying block $i$ in successful arrays and using the induction
hypothesis gives exactness at $C\cup A$ for each of six lines $A$
in block $i$. Take three forming a triangle. Intersect the first
two sets, then intersect the result with the third. In block $i$
the two modular identities are $2+2=3+1$ and $1+2=3+0$.
The other blocks agree throughout. Thus $C$ is exact, proving
the induction step.

There is at least one successful array. Keeping a single block
and varying its entries now gives six exact lines in that block
alone. Relabel so that the remaining line is $356$. Domination
makes $124$ independent. The lines $123,145,246$ put $3,5,6$
in its span, and $347$ puts $7$ there as well since $3,4$ are
independent. The block has rank three. This holds in every block,
and total rank $3t$ forces their spans to form a direct sum.
Lemma~\ref{lem:fano} identifies each restriction as the relaxation
of its remaining line.

\smallskip\noindent\emph{Weights.}
In an optimal cover the expected passing weight is at least one
and at most $\beta^t\beta^{-t}=1$. Thus every positive-weight
witness attains the probability bound, and every sampled array
has passing weight exactly one. Let $B$ have rows the possible
ordered local draws $\omega$, columns the seven lines $Z$, and
entry $\ind_{\{Z\notin\omega\}}$. The diagonal and off-diagonal
entries of $B^{\mathsf T}B$ are respectively $(6,5)$, $(30,20)$
and $(96,48)$ at orders one, two and three. For the last pair of
counts, each line belongs to twelve triangles and each pair to
four, and each triangle has six orderings. The weights are real, regardless of $K$. In all cases the
Gram matrix has the form $(a-b)I+b\mathbf 1\mathbf 1^{\mathsf T}$
with $a>b\ge0$ and is positive definite. Hence $B^{\otimes t}$ has full column
rank. The equation $B^{\otimes t}z=\mathbf 1$ has the constant
solution $(7-d)^{-t}$, since each row of $B$ has $7-d$ ones.
It is the only solution.
\end{proof}

In particular the number of positive entries of an optimal
fractional cover can be much larger than its total weight.
The uniqueness assertion identifies the weights on rank tables.
A given table may have many matrix realizations.

\section{Stability under additive errors}\label{sec:robust}

Exact contraction uses domination at every input. If domination is
relaxed, even a target basis may lose rank. We give a second argument
that allows this loss. Its local parameter compares $f$ with
\emph{all} linear ranks on $E$.

\subsection{An approximate covering problem}

Fix $\eps_-,\eps_+\ge0$. Allow any $K$-linear column rank $h$ on the
$t$ blocks satisfying
\begin{equation}\label{eq:approx}
       h(X)\ge F_t(X)-\eps_-t\qquad\text{for every }X.
\end{equation}
There is no total-rank restriction in this section.
A test $X$ is covered when $h(X)\le F_t(X)+\eps_+t$.
Thus a list covers all tests precisely when its pointwise minimum
lies in the prescribed interval everywhere. For fractional covers, use the constraints of \eqref{eq:LP}
with this coverage rule and index the weights by all linear rank
tables satisfying \eqref{eq:approx}. In particular, when
$\eps_-=\eps_+=0$ this class still allows excess total rank.

Let $\mu$ be a law on subsets of $E$ with $p=\mu(\varnothing)\in(0,1)$.
Let $L$ be the largest size of a set in its support. Define
\begin{equation}\label{eq:gap}
 a_\mu=\min_s \E_{A\sim\mu}|s(A)-f(A)|,\qquad c=p a_\mu ,
\end{equation}
where $s$ ranges over $K$-linear column ranks of arbitrary total rank
on $E$. The minimum exists since the set of rank tables is finite.
If $f$ is nonrepresentable and $\mu$ has full support then $a_\mu>0$.

\begin{theorem}[Two-sided error bound]\label{thm:robust}
Suppose $a_\mu>0$ and $u=\eps_-+\eps_+<c$. For independent
$X_1,\ldots,X_t$ with law $\mu$, put $X=\bigcup_i X_i$ on the
disjoint blocks. Every $h$ satisfying \eqref{eq:approx} obeys
\begin{equation}\label{eq:robust}
 \PP\{h(X)\le F_t(X)+\eps_+t\}
 \le \exp\!\left[-\frac{t}{L}
                 \left(c-u+u\log\frac{u}{c}\right)\right],
\end{equation}
where $0\log 0=0$. Every fractional cover has weight at least the
reciprocal of the right side.
\end{theorem}

For example, take $\mu(\varnothing)=1/2$ and distribute the
remaining mass uniformly over the nonempty sets. Nonrepresentability
and integrality give $c\ge1/[4(2^m-1)]$. The decay rate
$[c-u+u\log(u/c)]/L$ is strictly positive for $0\le u<c$.
Extra restrictions on the matrices preserve the bound. For $d$
rows with the same error budgets, independent sampling as in
\eqref{eq:concat} raises the weight lower bound to the $d$th power.

\subsection{Two separate estimates for rank decreases}

Write $Z=h(X)-F_t(X)+\eps_-t\ge0$, and let $Z_{i,A}$ denote its value
when the $i$th block is replaced by $A$. With $x_+=\max(x,0)$ and
$x_-=\max(-x,0)$, set
\begin{equation}\label{eq:RA}
 R_i=(Z-Z_{i,\varnothing})_+,\qquad
 D_i=\ind_{\{X_i=\varnothing\}}\max_{A\subseteq E}(Z-Z_{i,A})_+ .
\end{equation}
Thus $R_i$ measures a possible decrease on removing a block, and
$D_i$ a possible decrease on filling an empty block. Decrement
bounds of this type are used in concentration for self-bounding
functions \cite{blm,vondrak}. Here $h-F_t$ need not be submodular
on the entire ground set. We only use submodularity when the
available changes are in distinct blocks.

\begin{lemma}\label{lem:budget}
For every input,
\begin{equation}\label{eq:budget}
          \sum_i R_i\le Z,\qquad \sum_i D_i\le Z.
\end{equation}
\end{lemma}
\begin{proof}
For fixed $X_i$ the function on index sets
\[
 J\longmapsto h\left(\bigcup_{i\in J} X_i\right)
              -\sum_{i\in J} f(X_i)+\eps_-t
\]
is submodular and nonnegative. Remove the indices with $R_i>0$
successively. By diminishing returns, the decrease at each removal
is at least the decrease for that index at the full set.
The final value is nonnegative, giving the first bound.

For the second bound keep every occupied block fixed. In each empty
block with $D_i>0$ choose a maximizing set from \eqref{eq:RA}.
As a function of the indices filled, the new value is again
submodular, since the target increments add across blocks. Each
insertion has increment at most its increment at the initial input,
namely $-D_i$. Nonnegativity after all insertions proves the second
bound.
\end{proof}

\begin{example}[The two sums cannot be merged]\label{ex:mixed}
Let $K$ have characteristic different from two. Use the matrix $V$
of Lemma~\ref{lem:fano}, and let $P_k$ agree with $V$ in its first
$k$ columns and vanish elsewhere, for $k=1,2$. Consider
\[
            H_k=\begin{pmatrix} V&0\\ P_k&V\end{pmatrix}.
\]
Projection onto the first three coordinates and the contribution
from the second block give rank at least $F_2(X)$ at each test.
The total rank is six. The last five columns of $V$ span $K^3$,
so the first block has rank $3+k$ and the second has rank three.
After quotienting by the first block, the second has rank $3-k$.
At $X=(E,\varnothing)$ and zero errors, $Z=k$. Removing the first
block or filling the second with $E$ brings $Z$ to zero.
Thus $R_1=D_2=Z>0$.
\end{example}

\subsection{A conditional exponential estimate}

\begin{proof}[Proof of Theorem~\ref{thm:robust}]
Fix all coordinates except $i$. With $C=\bigcup_{j\ne i}X_j$ put
\[
 s(A)=h(C\cup A)-h(C),\qquad
 e(A)=Z_{i,A}-Z_{i,\varnothing}=s(A)-f(A).
\]
Quotienting by the span of $C$ shows that $s$ is an allowed local
rank in \eqref{eq:gap}. Its discrepancy can have either sign, as
Example~\ref{ex:mixed} illustrates. We have $e(\varnothing)=0$,
$|e(A)|\le L$ on the support, and $\E_\mu|e|\ge a_\mu$.

Let $\theta\ge0$, $Y=\exp(-\theta Z)$,
$Y_0=\exp(-\theta Z_{i,\varnothing})$ and $b=\exp(-\theta L)$.
Write $\E_i$ for expectation over the $i$th coordinate alone and
$z=\E_\mu e_-$. Then
\[
 \E_i[YR_i]\ge Y_0 b\,\E_\mu e_+,\qquad
 \E_i[YD_i]=pY_0\max_A e(A)_-\ge \frac{pY_0}{1-p}\,z .
\]
The last inequality uses the zero contribution at the empty set.
Consequently
\begin{equation}\label{eq:cond}
 \E_i[Y(pR_i+(1-p)D_i)]
 \ge pY_0\big[b a_\mu+(1-b)z\big].
\end{equation}
On $0\le x\le L$ convexity gives
$e^{\theta x}\le 1+(b^{-1}-1)x/L$. Discarding the decrease of
$Y/Y_0$ where $e\ge0$ gives
\[
 \E_iY\le Y_0[1+(b^{-1}-1)z/L].
\]
Since $a_\mu\le L$, the right side of \eqref{eq:cond} is at least
$p b a_\mu\E_iY$. Take expectations, sum over $i$ and apply the two
bounds in \eqref{eq:budget} with coefficients $p$ and $1-p$. This yields
\[
 \E[YZ]\ge t c e^{-\theta L}\E Y.
\]
In particular $\E Z\ge tc$. For
$G(\theta)=-\log\E\exp(-\theta Z)$ we have
$G'(\theta)=\E[YZ]/\E Y$. Integrating from zero gives
\begin{equation}\label{eq:lap}
        G(\theta)\ge \frac{tc}{L}(1-e^{-\theta L}).
\end{equation}
Coverage means $Z\le ut$. Its probability is bounded by
$\exp(\theta ut-G(\theta))$. Choose $\theta=L^{-1}\log(c/u)$
if $u>0$, and let $\theta$ tend to infinity if $u=0$. This proves
\eqref{eq:robust}. Averaging the fractional covering constraints
under $\mu^{\otimes t}$ gives the claimed lower bound on total weight.
\end{proof}

\section{The Fano matroid with additive errors}\label{sec:gap}

\subsection{An optimal absolute-error distribution}

Throughout this section $\ch K\ne2$. The distribution used for exact interpolation need not detect a
general conditional rank. For instance, zeroing a point on the relaxed line of a
single-line relaxation preserves all seven line ranks. We now determine
the largest possible gap in \eqref{eq:gap} for a fixed empty-set mass.

\begin{theorem}\label{thm:gap}
For $M=F_7$, $\ch K\ne2$ and $0<p<1$,
\begin{equation}\label{eq:fantarget}
    \max_{\mu:\,\mu(\varnothing)=p}a_\mu
          =\frac{3(1-p)}{28}.
\end{equation}
An optimal law assigns the mass $1-p$ to the triples, in proportion
to weight $12$ on each line and weight $1$ on each basis.
\end{theorem}
\begin{proof}
First we give a distribution on linear ranks to bound every possible
test law. For each point $i$, relax a line through $i$ using
Lemma~\ref{lem:fano} and replace column $i$ by zero. Its new rank
is $s_i(A)=f(A\setminus\{i\})$, since no set avoiding $i$ has been
changed by that relaxation. Give each of the seven ranks $s_i$
probability $1/28$ and each single-line relaxation probability
$3/28$. The probabilities sum to one. On any line the expected
absolute discrepancy is $3/28$, coming from one relaxation. On
any other set $A$ only those $i$ with $f(A\setminus\{i\})<f(A)$
contribute. Every such $i$ belongs to every basis of the restriction,
so at most three contribute. The empty set gives zero. Averaging
over any test law proves the upper bound.

For the lower bound the total weight on triples is $7\cdot12+28=112$.
We show that each column rank $s$ incurs at least $12$ units of
weighted absolute error. An incorrect line suffices by integrality.
If a column vanishes, all $\binom62-3=12$ target bases containing that
point fail. If no target basis survives, the loss is at least $28$. We may therefore assume that all line ranks are correct,
all columns are nonzero, and at least one target basis remains
independent.

By a binary change of labels suppose this basis is $124$. Use its
three columns as coordinate axes. The lines $123,145,246$ put
$3,5,6$ in the corresponding coordinate planes. Since $3$ and $4$
are independent, $347$ puts $7$ in the same three-space. Write
$7=(x,y,z)$. If all three coordinates are nonzero, diagonal scaling
gives the determinant contradiction in Lemma~\ref{lem:fano}.
Permuting the axes reduces the other cases to the following.
\begin{itemize}
\item If $x=0$ and $yz\ne0$, then $347,257,167$ give
$3\parallel2$, $5\parallel4$ and $6\parallel7$, respectively.
All points except $1$ lie in the plane of $2$ and $4$, in three
parallel pairs. At most $\binom32\,2^2=12$ independent triples survive.
\item If only $z$ is nonzero, then $7\parallel4$, and $257,167$
give $5\parallel4$ and $6\parallel4$. Every independent triple
uses one of $4,5,6,7$ and two of $1,2,3$. There are at most
$4\binom32=12$ choices.
\end{itemize}
Thus in both cases at least $28-12=16$ target bases fail. This
proves the required lower bound of $12$ units in all cases. After
normalization it is $12(1-p)/112$, as claimed.
\end{proof}

The theorem gives $c=3/112$ at $p=1/2$, the maximum of $p a_\mu$.
Here $L=3$, so Theorem~\ref{thm:robust} applies whenever
$\eps_-+\eps_+<3/112$. At zero error it gives a lower bound
$\exp(t/112)$ even without a total-rank constraint. The value
$3/112$ optimizes this local parameter. It does not assert an exact
transition for approximate covers.

\begin{proposition}[Smallest support detecting nonrepresentability]\label{prop:ten}
In characteristic different from two, the minimum number of subsets
of $F_7$ whose ranks cannot all be matched by a linear rank of
arbitrary total rank, without a domination requirement, is ten.
One choice consists of the seven lines and $124,357,126$.
\end{proposition}
\begin{proof}
Each line is indispensable by its single-line relaxation. The seven
ranks $s_i$ in the previous proof pass all lines. Each extra set
excludes at most three of them, so at least three extra sets are needed.

Conversely suppose all ten ranks match. The three specified bases
ensure that every column is nonzero. In the coordinates of $124$,
the preceding proof again puts $7=(x,y,z)$ in the same three-space.
If $z=0$, the line $347$ makes $7$ parallel to $3$, contrary to
$357$ being a basis. If $y=0$, the line $257$ similarly makes $7$
parallel to $5$. With $yz\ne0$, if $x=0$ then $347$ and $257$ force
$3\parallel2$ and $5\parallel4$. This puts $3,5,7$ in the plane of $2,4$,
again impossible. All three coordinates are nonzero, giving the
same determinant contradiction.
\end{proof}

\subsection{The one-sided threshold}

The constant $3/112$ comes from an absolute-error comparison.
A line test also provides information about the effect of adding
a point. This extra information gives a sharp threshold for the
one-sided problem.

\begin{lemma}\label{lem:outside}
Let $s$ be any $K$-linear rank on the seven points, without a
domination or total-rank assumption. Let $n$ count Fano lines
$A$ with $s(A)=3$, and let $q$ count Fano lines $A$ such that
$s(A\cup\{x\})=s(A)$ for some $x\notin A$. Then $n+2q\ge3$.
\end{lemma}
\begin{proof}
If a column is zero, the four lines avoiding it contribute to $q$.
If two nonzero columns are parallel, the four lines containing
exactly one of them contribute. Assume henceforth that all columns
are nonzero and pairwise nonparallel. If the total rank is two,
all lines contribute to $q$.

Suppose the total rank is at least three. If $n=0$, choose any
independent triple. It is a target basis, so we may relabel it as
$124$. The proof of Theorem~\ref{thm:gap} puts all columns in its
span. If all coordinates of $7$ are nonzero, the determinant
of $356$ contradicts $n=0$. A zero coordinate forces a parallel
pair by the two cases in that proof. Thus $n\ge1$.

For $n\ge3$ the assertion is immediate. It remains to consider
$n=1,2$. Fix a line $A$ with $s(A)=3$.
Each pair of the four outside points determines a line whose third
point lies in $A$. These six lines are distinct, and at most one
has rank three. Choose three outside points avoiding that exceptional
pair, if present. Their three pairs give three distinct points of
$A$, since in the binary labelling the third point of a pair is
its sum. Each such point lies in the linear span of the corresponding
pair, which is independent. Hence the span of the three outside
points contains the rank-three span of $A$, and the two spans
coincide. In particular $A$ contributes to $q$, as required.
\end{proof}

\begin{theorem}[One-sided threshold at order one]\label{thm:threshold}
Suppose $\ch K\ne2$. For $F_7^{\oplus t}$ let $X$ be the union
of independent uniform
lines in the $t$ blocks. If $h$ satisfies \eqref{eq:approx} and
$0\le u=\eps_-+\eps_+<1/7$, then
\begin{equation}\label{eq:seventh}
 \PP\{h(X)\le F_t(X)+\eps_+t\}
 \le \exp\!\left[-\frac{t}{2}
          \left(\frac17-u+u\log(7u)\right)\right].
\end{equation}
Here $u\log(7u)$ is zero at $u=0$. When $\eps_-=0$, for each
fixed $0\le\eps_+<1/7$ the required fractional weight grows at
least exponentially. At $\eps_+\ge1/7$, seven
matrices suffice at every length. Both conclusions hold with or
without the requirement of total rank $3t$.
\end{theorem}
\begin{proof}
Retain the notation $Z,R_i,Y$ of Section~\ref{sec:robust} and put
\[
    J_i=\max_{A\supseteq X_i}(Z-Z_{i,A}).
\]
We still have $\sum_i R_i\le Z$. Also $\sum_i J_i\le Z$ by
successively adding the selected extra points in distinct blocks,
as in Lemma~\ref{lem:budget}. Indeed the increments of $F_t$ add
across blocks and the increments of $h$ can only decrease.

Condition on all blocks except $i$ and form the local rank $s$
as before. On a line $X_i$ the quantity $R_i$ equals one if
$s(X_i)=3$ and zero otherwise. The quantity $J_i$ equals one
precisely if an outside point belongs to the span of $X_i$,
since any strict enlargement raises the target rank by one.
Lemma~\ref{lem:outside} gives
$\E_i[(R_i+2J_i)/3]\ge1/7$. Two Fano lines intersect in one point,
so their $s$-ranks differ by at most two. The target rank is constant
on the lines. Therefore $\min Y\ge e^{-2\theta}\max Y$ over the
seven choices in this coordinate, and
\[
 \E_i[Y(R_i+2J_i)/3]\ge \tfrac17 e^{-2\theta}\E_iY.
\]
Sum and apply the two decrement bounds. This gives
$G'(\theta)\ge(t/7)e^{-2\theta}$ for the line distribution.
Integrate as in \eqref{eq:lap} and use
$\theta=\tfrac12\log(1/(7u))$ for $u>0$, or take the limit
$\theta\to\infty$ at zero. This proves \eqref{eq:seventh}. This proof uses no mass at the empty set.
Averaging the covering constraints gives the weight lower bound.

For the upper bound, take the seven witnesses which each repeat
one fixed single-line relaxation in every block. For an arbitrary
test, each block contributes one unit of excess to at most one
of these witnesses. The sum of their excesses is at most $t$.
One therefore has excess at most $\lfloor t/7\rfloor$.
\end{proof}

The threshold compares fixed errors per copy as $t$ varies.
The upper bound chooses a witness after seeing one test. It makes
no claim that the same choice works for several simultaneous tests.

\section{Comparison of the bounds and verification}\label{sec:end}

The Fano example separates three questions in characteristic
different from two. Seven lines rule out a dominating rank-three
witness exact on those lines. Detecting failure against arbitrary
linear ranks requires ten tests. For one-sided approximation, seven
lines suffice again because enlargements of the lines can be used
to bound the error even when those enlargements have probability
zero. In particular, $3/112$ optimizes the local expression in
\eqref{eq:gap}, while $1/7$ is the actual threshold in
Theorem~\ref{thm:threshold}.

\Needspace{10\baselineskip}
The table gives exact success probabilities for the matrices
$H_k$ of Example~\ref{ex:mixed}
over $\F_3$, including $H_0$ with $P_0=0$. In the first column of
probabilities each block is uniform on the empty set and seven lines,
as in \eqref{eq:tilt}. The other columns use the three distributions
in Theorem~\ref{thm:F}, independently in the two blocks.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$k$ & Empty set and lines & Single line & Ordered pair & Ordered triangle\\
\midrule
0 & $49/64$ & $36/49$ & $25/49$ & $16/49$\\
1 & $37/64$ & $27/49$ & $27/98$ & $13/112$\\
2 & $7/16$  & $20/49$ & $67/441$ & $5/98$\\
\bottomrule
\end{tabular}
\end{center}
The accompanying Python program independently checks \eqref{eq:elig} for Theorem~\ref{thm:F}. It enumerates all
nonempty $S_j$ with proper union up to permutation of the rows.
The respective counts at orders one through three are $126$, $7\,035$
and $212\,247$, with maximum ratios $6/7$, $5/7$ and $4/7$ when
the denominator is positive. It also computes the table by modular
elimination on all $2^{14}$ subsets for each matrix. It checks
\eqref{eq:contract} in both block orders and the conditional bound
$\E_i[Y(pR_i+(1-p)D_i)]\ge p b a_\mu\E_iY$ at
$e^{-\theta}=7/8$ for the optimizing law with $p=1/2$ in
Theorem~\ref{thm:gap}. A second count fixes each omitted line in turn
and checks the equality cases of \eqref{eq:elig} by inclusion--exclusion.
The program also verifies the local Gram matrices, the geometry of
Lemma~\ref{lem:outside} and the seven repeated relaxations up to
length eight. All proofs are independent of the program.

The general bounds leave a quantitative question. For a feasible
order $d$, what conditions give $R_d(M)=\log w_d^*(M)$?
By \eqref{eq:rate} this equality is equivalent to exact
multiplicativity of the fractional width at every length. A strict
saving at even one length would therefore lower the asymptotic rate.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.


\begin{thebibliography}{99}
\bibitem{barasz} M. B\'ar\'asz, K. B\'erczi, T. Kir\'aly, T. Oki,
Y. Yamaguchi and Y. Yokoi,
Matroid intersection under minimum rank oracle,
\href{https://arxiv.org/abs/2407.03229v2}{arXiv:2407.03229v2} (2025).

\bibitem{blm} S. Boucheron, G. Lugosi and P. Massart,
On concentration of self-bounding functions,
\emph{Electron. J. Probab.} \textbf{14} (2009), 1884--1899.
\href{https://doi.org/10.1214/EJP.v14-690}{DOI}.

\bibitem{bonin} J. E. Bonin,
A construction of infinite sets of intertwines for pairs of matroids,
\emph{SIAM J. Discrete Math.} \textbf{24} (2010), 1742--1752.
\href{https://doi.org/10.1137/100787696}{DOI}.
\href{https://arxiv.org/abs/1003.1120}{arXiv:1003.1120}.

\bibitem{cho} C. Cho and J. Oxley,
Weak maps and the Tutte polynomial,
\emph{Adv. Appl. Math.} \textbf{170} (2025), 102933.
\href{https://doi.org/10.1016/j.aam.2025.102933}{DOI}.

\bibitem{dfz} R. Dougherty, C. Freiling and K. Zeger,
Achievable rate regions for network coding,
\emph{IEEE Trans. Inform. Theory} \textbf{61} (2015), 2488--2509.
\href{https://doi.org/10.1109/TIT.2015.2403315}{DOI}.
\href{https://arxiv.org/abs/1311.4601}{arXiv:1311.4601}.

\bibitem{ff} S. P. Fekete, R. T. Firla and B. Spille,
Characterizing matchings as the intersection of matroids,
\emph{Math. Methods Oper. Res.} \textbf{58} (2003), 319--329.
\href{https://doi.org/10.1007/s001860300301}{DOI}.

\bibitem{li} Y. Li,
Foundations of quantitative transfer theory: Obstruction depth,
covering width, and sharp rank interpolation,
\href{https://hexagonmath.org/2612.09352v1}{Hexagon preprint 2612.09352v1} (2026).

\bibitem{lovasz} L. Lov\'asz,
On the ratio of optimal integral and fractional covers,
\emph{Discrete Math.} \textbf{13} (1975), 383--390.
\href{https://doi.org/10.1016/0012-365X(75)90058-8}{DOI}.

\bibitem{oxley} J. Oxley,
\emph{Matroid Theory}, 2nd ed., Oxford University Press, 2011.
\href{https://doi.org/10.1093/acprof:oso/9780198566946.001.0001}{DOI}.

\bibitem{pv} R. A. Pendavingh and J. G. van der Pol,
Counting matroids in minor-closed classes,
\emph{J. Combin. Theory Ser. B} \textbf{111} (2015), 126--147.
\href{https://doi.org/10.1016/j.jctb.2014.10.001}{DOI}.

\bibitem{su} E. R. Scheinerman and D. H. Ullman,
\emph{Fractional Graph Theory: A Rational Approach to the Theory of Graphs},
Wiley, 1997. \href{https://www.ams.jhu.edu/ers/wp-content/uploads/2015/12/fgt.pdf}{Authors' electronic edition} (2008).

\bibitem{vondrak} J. Vondr\'ak,
A note on concentration of submodular functions,
\href{https://arxiv.org/abs/1005.2791}{arXiv:1005.2791} (2010).
\end{thebibliography}
\end{document}